\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={An absolutely convergent animal expansion for the square-lattice site threshold},
  pdfauthor={Yutong Zhang and Yaoran Yang},
  pdfsubject={Bernoulli site percolation and statistical mechanics},
  pdfkeywords={square lattice, site percolation, lattice animals, matching lattice}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\cA}{\mathcal A}
\newcommand{\pc}{p_{\mathrm c}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[An animal expansion for the square-lattice site threshold]%
{An absolutely convergent animal expansion\\
for the square-lattice site threshold}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{December 15, 2026}

\begin{document}
\begin{abstract}
We express the critical probability for nearest-neighbour Bernoulli site
percolation on $\Z^2$ as an absolutely convergent sum of rational numbers.
The expansion pairs finite clusters on the square lattice at density $p$
with finite clusters on its matching lattice at density $1-p$.
We group the contributions of ordered lists of rooted lattice animals
by the number of entries from each lattice. The weights also depend on
cluster sizes and vertex boundary sizes. For each integer $M\ge1$, the
sum of the absolute values of the terms for lists longer than $M$ is at most
$1/(M+1)+2/\sqrt M$.
A second bound controls the error when we also limit the size of each
cluster together with its vertex boundary. Both cutoffs can be chosen
equal, and the resulting rational error bound tends to zero.
\end{abstract}
\maketitle

\section{The series}
Let $G_4$ be the nearest-neighbour square lattice on $\Z^2$. Its matching
lattice $G_8$ has both diagonals of each unit square as additional edges.
The diagonals cross without creating a vertex. Under $\PP_p$ each site is
open with probability $p$, independently of the others. For $z\in\{4,8\}$
let
\[
 q_z=\inf\{p\in[0,1]\colon
      \PP_p(0\text{ belongs to an infinite open cluster in }G_z)>0\}.
\]
Write $\pc=q_4$ for the square-lattice site threshold.
Jacobsen \cite[Eq.~(2)]{jacobsen} estimates $\pc$ as $0.59274605079210(2)$.

A \emph{rooted lattice animal} in $\cA_z$ is a finite $G_z$-connected
vertex set $A$ containing $0$. Distinct subsets are counted separately.
Write
\[
 a(A)=|A|-1,\qquad b(A)=|\partial_z A|,\qquad d(A)=a(A)+b(A),
\]
where $\partial_z A$ is the set of all vertices outside $A$ adjacent
to at least one vertex of $A$ in $G_z$, including such vertices in holes.
The index $z$ of $\cA_z$ specifies the boundary used in $b$ and $d$.

For $\mathbf A\in\cA_4^j$ and $\mathbf B\in\cA_8^{m-j}$ put
\[
 u=\sum_{A\in\mathbf A}a(A)+\sum_{B\in\mathbf B}b(B),\qquad
 v=\sum_{A\in\mathbf A}b(A)+\sum_{B\in\mathbf B}a(B).
\]
The lists are ordered and repetitions count with multiplicity.
There is one list of length zero, which contributes zero to both sums.

\begin{theorem}\label{t:main}
The square-lattice site threshold satisfies
\begin{equation}\label{eq:value}
\pc=\frac12+\sum_{m=1}^{\infty}\frac1{2^{m+1}}
 \sum_{j=0}^{m}\frac{2j-m}{m}\binom mj
 \sum_{\substack{\mathbf A\in\cA_4^j\\\mathbf B\in\cA_8^{m-j}}}
 \frac{u!\,v!}{(u+v+1)!}.
\end{equation}
The individual rational summands are absolutely summable. For every
integer $M\ge1$, the sum of their absolute values over $m>M$ is at most
$1/(M+1)+2/\sqrt M$.
\end{theorem}

At each fixed $m$ the inner sum ranges over animals of unbounded
size. Theorem~\ref{t:cut} gives an error bound for a finite sum.

\section{Percolation estimates with a forced origin}
The two graphs form a matching pair, with all square faces assigned to
$G_8$ for the addition of diagonals. For the one-ended square tiling,
Grimmett and Li \cite[Theorem~1.1, part~a]{gl} give
$p_{\rm u}(G_4)+q_8=1$, where $p_{\rm u}$ is the threshold for a unique
infinite open cluster. Since $G_4$ is amenable, uniqueness gives
$p_{\rm u}(G_4)=q_4$ \cite[Remark~1.4]{gl}. Thus
\begin{equation}\label{eq:matching}
 q_4+q_8=1.
\end{equation}
There are at most $z(z-1)^{n-1}$ self-avoiding paths of length $n\ge1$
from $0$ in $G_z$. Each is open with probability $p^{n+1}$ under $\PP_p$.
A union bound gives $q_z\ge 1/(z-1)$, so \eqref{eq:matching} puts both
thresholds in $(0,1)$.

Fix $G=G_z$ and write $q=q_z$. Under $\PP_p^0$ the origin is open
and the remaining sites have the independent Bernoulli law of parameter
$p$. Let $C_0$ denote the open cluster of the origin, empty if $0$ is
closed. For $0<p<1$,
\[
 F_z(p)=\PP_p^0(|C_0|<\infty),\qquad
 \PP_p(|C_0|=\infty)=p\bigl(1-F_z(p)\bigr).
\]
We adapt the finite-set proof of sharpness in Duminil-Copin and
Tassion \cite[\S\S1.2--1.4]{dct}, counting each boundary vertex once.

\begin{lemma}\label{l:sharp}
For $q<p<1$,
\begin{equation}\label{eq:odds}
 F_z(p)\le\frac{q(1-p)}{p(1-q)}\le\frac{1-p}{1-q}.
\end{equation}
For each $0<p<q$, the probability under $\PP^0_p$ that $0$ is connected
to graph distance $n$ decays exponentially in $n$.
\end{lemma}

\begin{proof}
Let $B_n$ be the graph ball of radius $n$ about $0$, and let
$H_n=\{v\colon \operatorname{dist}_G(0,v)=n\}$. Set
$f_n(p)=\PP^0_p(0\leftrightarrow H_n)$. Stopping a path at its first
visit to $H_n$ shows that this event depends only on $B_n$.
Since the graph is locally finite, $f_n(p)\downarrow1-F_z(p)$.

For a finite set $S\ni0$ and $y\in\partial S=\partial_z S$, let $A_y(S)$
be the event that $0$ reaches a neighbour of $y$ by an open path in $S$.
A path of length zero is allowed. Define
\[
\begin{aligned}
 \varphi_p(S)&=p\sum_{y\in\partial S}\PP_p^0(A_y(S)),\\
 t&=\sup\{p\in[0,1]\colon \varphi_p(S)<1
                 \text{ for some finite } S\ni0\}.
\end{aligned}
\]
For $S=\{0\}$ we have $\varphi_p(S)=zp$. Each $\varphi_p(S)$
is nondecreasing in $p$, so for every $p<t$ there is such a set $S$.

Fix $0<p<t$, choose such an $S$ and take an integer $L\ge1$ with
$S\cup\partial S\subseteq B_L$. Let $K$ be the cluster of $0$ in the
subgraph induced by $S$. For any possible value $K_0$, the event
$\{K=K_0\}$ requires exactly that $K_0$ be open and $S\cap\partial K_0$
closed. All other sites retain their independent Bernoulli law.

On an open path from $0$ to $H_n$, $n>L$, take the vertex $y$ immediately
after the last visit to $K$. Every open neighbour of $K$ in $S$ belongs
to $K$, so $y\in\partial S$. The remaining path avoids $K$ and reaches
graph distance at least $n-L$ from $y$. It may re-enter $S\setminus K$.
Conditional on $K$, a specified
$y\in\partial S$ adjacent to $K$ is open with probability $p$.
To bound the probability of the continuation, delete $K$ and keep
$S\cap\partial K$ closed. Restoring independent Bernoulli sites at these
vertices can only increase the probability of a connection from $y$.
By translation invariance the conditional probability of $y$ being open
and having such a continuation is at most $p f_{n-L}(p)$. A union bound
over possible exit sites gives
\[
 f_n(p)\le p f_{n-L}(p)\sum_{y\in\partial S}\PP_p^0(A_y(S))
          =\varphi_p(S)f_{n-L}(p).
\]
Iteration gives exponential decay since $\varphi_p(S)<1$. In particular
$t\le q<1$.

For the reverse inequality, fix $n\ge1$. Query all sites of $H_n$, then
explore their open clusters in $B_n$ by querying the unexamined
neighbours of reached open sites. Use a fixed order to resolve ties.
Call the exploration a failure if it does not reach $0$. On failure,
the unexamined set $S$ contains $0$ since $0$ is forced open, and
$S\subseteq B_{n-1}$. Every $y\in\partial S$ is a queried closed site
in $B_n$. If it were open, the exploration would have queried all its
neighbours in $B_n$. Opening $y$ connects it to $H_n$ because $y$ lies
on $H_n$ or was queried from a reached open site.

A fixed exploration record specifies only the states of the queried
sites, since each query is determined by the preceding answers.
Conditional on a failed record, the sites of $S\setminus\{0\}$ are
therefore independent Bernoulli variables with parameter $p$.
A site other than $0$ is \emph{pivotal} if flipping its state changes
whether $0$ is connected to $H_n$. For $y\in\partial S$, the event
$A_y(S)$ makes $y$ pivotal. Hence the conditional expected number of closed pivotal
sites on each failed record is at least $\varphi_p(S)/p$, which is at
least $1/p$ when $p>t$.

Pivotality of a site is independent of its own state under the original
forced-root law. Differentiating the finite product probability over
$B_n\setminus\{0\}$ one coordinate at a time gives Russo's formula.
Averaging the preceding bound over failed records yields, for $t<p<1$,
\[
 (1-p)f_n'(p)
 =\EE_p^0[\#\{\text{closed pivotal sites}\}]
 \ge \frac{1-f_n(p)}p .
\]
All neighbours of $0$ are closed with probability $(1-p)^z>0$, so
$f_n(p)<1$. Integrating $f_n'(p)/(1-f_n(p))\ge1/(p(1-p))$ gives
\[
 1-f_n(p)\le (1-f_n(r))\frac{r(1-p)}{p(1-r)}
 \le \frac{r(1-p)}{p(1-r)}
 \qquad(t<r<p<1).
\]
Letting $n\to\infty$ and then $r\downarrow t$ gives
$F_z(p)\le t(1-p)/(p(1-t))<1$ for $t<p<1$. Thus $q\le t$, proving
$t=q$. The second inequality in \eqref{eq:odds} follows from $q/p<1$.
\end{proof}

\section{Recovering the threshold from finite clusters}
\begin{proof}[Proof of Theorem~\ref{t:main}]
For $0<p<1$ the event $\{C_0=A\}$ requires precisely that all sites
of $A$ be open and all sites of $\partial_z A$ closed. The origin is
already open under $\PP_p^0$. Summing over the disjoint finite-cluster
events gives
\[
 F_z(p)=\sum_{A\in\cA_z}p^{a(A)}(1-p)^{b(A)}.
\]
Put $x=F_4(p)$, $y=F_8(1-p)$ and $w=(x+y)/2$.
By \eqref{eq:matching} and Lemma~\ref{l:sharp},
\[
 \begin{array}{lll}
 0<p<\pc & x=1, & y<1,\\
 \pc<p<1 & x<1, & y=1 .
 \end{array}
\]
Thus $|x-y|=2-x-y$ and $w<1$ for $p\ne\pc$.
Set $\sigma(p)=\operatorname{sgn}(\pc-p)$, with $\sigma(\pc)=0$.
Integrating the sign function and expanding the geometric series give
\begin{equation}\label{eq:extract}
 \begin{aligned}
 \pc&=\frac12+\frac12\int_0^1\sigma(p)\dd p,\\
 \sigma(p)&=\frac{x-y}{2-x-y}
    =\sum_{m\ge1}\frac{(x-y)(x+y)^{m-1}}{2^m}
    \quad(p\ne\pc).
 \end{aligned}
\end{equation}
The value at the single critical parameter does not affect the integral.

The coefficient of $x^jy^{m-j}$ in $(x-y)(x+y)^{m-1}$ is
\begin{equation}\label{eq:coef}
 \binom{m-1}{j-1}-\binom{m-1}{j}
    =\frac{2j-m}{m}\binom mj ,
\end{equation}
where out-of-range binomial coefficients vanish. We combine the two
coefficients before taking absolute values. For even $m$ the term
with $j=m/2$ cancels exactly.

Fix $p\ne\pc$ in $(0,1)$ and let $Z_m$ have the binomial distribution
with parameters $m$ and $r=x/(x+y)$. The expansion of each monomial
$x^jy^{m-j}$ into ordered lists has nonnegative terms. Thus by Tonelli's
theorem the sum of the absolute integrands at level $m$, including the
factor $1/2$ in \eqref{eq:extract}, is
\[
 \frac{1}{2^{m+1}}\sum_{j=0}^m
       \left|\frac{2j-m}{m}\right|\binom mj x^jy^{m-j}
 =\frac{w^m}{2}\EE\left|\frac{2Z_m}{m}-1\right|.
\]
Since $|2r-1|=(1-w)/w$ and
$\EE|Z_m-mr|\le\sqrt{mr(1-r)}\le\sqrt m/2$ by Cauchy--Schwarz,
\begin{equation}\label{eq:bin}
 \frac{w^m}2\EE\left|\frac{2Z_m}{m}-1\right|
 \le\frac12\left((1-w)w^{m-1}+\frac{w^m}{\sqrt m}\right).
\end{equation}

By \eqref{eq:odds}, $y\le p/\pc$ for $p<\pc$ and
$x\le(1-p)/(1-\pc)$ for $p>\pc$. Use $s=p/\pc$ on the first
interval and $s=(1-p)/(1-\pc)$ on the second. Their lengths sum
to one, so for integers $m\ge1$,
\begin{equation}\label{eq:w}
 \int_0^1 w^m\dd p\le \int_0^1\left(\frac{1+s}{2}\right)^m\dd s
 =\frac{2(1-2^{-m-1})}{m+1}.
\end{equation}
For $w<1$ the sum of $(1-w)w^{m-1}$ over $m>M$ is $w^M$.
We sum \eqref{eq:bin} and use \eqref{eq:w} to bound the absolute tail by
\[
 \frac12\int_0^1 w^M\dd p+
 \sum_{m>M}\frac{1}{(m+1)\sqrt m}
 \le \frac{1}{M+1}+\int_M^\infty s^{-3/2}\dd s
 =\frac{1}{M+1}+\frac{2}{\sqrt M}.
\]
Each of the first $M$ levels has absolute mass at most $1/2$ since
$|2Z_m/m-1|\le1$. Fubini's theorem now permits termwise integration
in any order. In $x^jy^{m-j}$ a list pair contributes $p^u(1-p)^v$,
with the exponents interchanged for each factor from $G_8$ because
its density is $1-p$. The beta integral
\[
 \int_0^1p^u(1-p)^v\dd p=\frac{u!\,v!}{(u+v+1)!}
\]
and \eqref{eq:coef} give \eqref{eq:value}.
\end{proof}

\section{Finite truncation and error bounds}
For positive integers $M,D$, let $P_{z,D}(p)$ be the sum defining
$F_z(p)$ restricted to $d(A)\le D$. Every included animal lies in
$[-D,D]^2$ since it contains at most $D+1$ vertices and each step has
maximum norm one. Its boundary is computed in the full lattice.
These finite sums are polynomials with integer coefficients. Put
\[
 X=P_{4,D}(p),\qquad Y=P_{8,D}(1-p),\qquad W=(X+Y)/2.
\]
Let $S_{M,D}$ be the sum in \eqref{eq:value}, including $1/2$, restricted
to $m\le M$ and $d\le D$ for each list entry. By \eqref{eq:coef},
\begin{equation}
 S_{M,D}=\frac12+\frac14\int_0^1(X-Y)
                  \sum_{k=0}^{M-1}W^k\dd p. \label{eq:finite}
\end{equation}
Define
\begin{equation}\label{eq:IJ}
 I=\int_0^1 X^M\dd p,\qquad J=\int_0^1 Y^M\dd p.
\end{equation}
All three integrals are rational since a monomial $p^k$ integrates
to $1/(k+1)$ over $[0,1]$.

\begin{theorem}\label{t:cut}
For all positive integers $M,D$,
\begin{equation}\label{eq:error}
 |\pc-S_{M,D}|\le E_{M,D}:=
  1-I-J+\frac{2-2^{-M-1}}{M+1}.
\end{equation}
The same integrals give the bounds
\begin{equation}\label{eq:direct}
 \frac{(M+1)I-1}{M}\le\pc\le \frac{(M+1)(1-J)}{M}.
\end{equation}
With $D=M\to\infty$, the error bound in \eqref{eq:error} and the
width of \eqref{eq:direct} both tend to zero.
\end{theorem}

\begin{proof}
Write $R=\sum_{k=0}^{M-1}W^k$ and $H=(X-Y)R/2$. Since
$(1-W)R=1-W^M$,
\[
 \frac{1-H}{2}=\frac{W^M}{2}+\frac{1-X}{2}R,\qquad
 \frac{1+H}{2}=\frac{W^M}{2}+\frac{1-Y}{2}R.
\]
Both expressions are nonnegative. For $T=X$ or $T=Y$ we have
$0\le W\le (1+T)/2$, so
\[
 \frac{1-T}{2}R
 \le \frac{1-T}{2}\sum_{k=0}^{M-1}\left(\frac{1+T}{2}\right)^k
 =1-\left(\frac{1+T}{2}\right)^M\le1-T^M .
\]
For $p<\pc$ take $T=X$ and for $p>\pc$ take $T=Y$.
By \eqref{eq:extract}, \eqref{eq:finite} and $W\le w$,
\begin{equation}\label{eq:err2}
 |\pc-S_{M,D}|\le
 \frac12\int_0^1w^M\dd p+
 \int_0^{\pc}(1-X^M)\dd p+\int_{\pc}^1(1-Y^M)\dd p .
\end{equation}
The last two terms sum to $1-I-J$ plus the two integrals
\[
 \int_{\pc}^1 X^M\dd p\le\frac{1-\pc}{M+1},\qquad
 \int_0^{\pc}Y^M\dd p\le\frac{\pc}{M+1}.
\]
These bounds follow from $X\le x$, $Y\le y$ and \eqref{eq:odds}.
Applying \eqref{eq:w} to the first term of \eqref{eq:err2} gives
\eqref{eq:error}. Since $X,Y\le1$ on the remaining intervals,
\[
 I\le\pc+\frac{1-\pc}{M+1},\qquad J\le1-\pc+\frac{\pc}{M+1}.
\]
Rearranging proves \eqref{eq:direct}.

Now put $D=M$. Fix $z$ and $0<p<q_z$. For $M\ge8$, choose
$n=\lfloor(\sqrt{M+1}-1)/2\rfloor$, so $n\ge1$ and $(2n+1)^2-1\le M$.
If the cluster does not reach graph distance $n$, it lies in $B_{n-1}$
and its boundary lies in $B_n\subseteq[-n,n]^2$.
Then $d(C_0)\le(2n+1)^2-1$. Thus every omitted cluster, including any
infinite one, reaches distance $n$. By Lemma~\ref{l:sharp},
\[
 0\le 1-P_{z,M}(p)^M\le M(1-P_{z,M}(p))
 \le M C_p e^{-c_p n}\longrightarrow0
\]
for positive constants depending on $p$ and $z$, since $n$ grows as
$\sqrt M/2$. For $q_z<p<1$, $P_{z,M}(p)^M\le F_z(p)^M\to0$.
The integrands in \eqref{eq:IJ} are bounded by one and converge almost
everywhere to the indicators of $(0,\pc)$ and $(\pc,1)$, respectively.
Dominated convergence gives $I\to\pc$ and $J\to1-\pc$.
Substitution into \eqref{eq:error} and \eqref{eq:direct} proves both limits.
\end{proof}

\begin{corollary}
For any positive rational $\varepsilon$, test $M=1,2,\ldots$ in order
and return $S_{M,M}$ at the first $M$ with $E_{M,M}<\varepsilon$.
This procedure terminates and has absolute error less than $\varepsilon$.
\end{corollary}

\begin{proof}
Each test uses finitely many animals and exact rational arithmetic.
Theorem~\ref{t:cut} gives $E_{M,M}\to0$ and the stated error guarantee.
\end{proof}

\section{Examples and scope}
At $D=4$ the only admissible animal is the singleton in $G_4$.
Thus $X=(1-p)^4$, $Y=0$ and
\[
 S_{4,4}=\frac12+\sum_{m=1}^4\frac{1}{2^{m+1}(4m+1)}
        =\frac{181567}{318240}.
\]
At $D=8$ a nearest-neighbour pair has six external neighbours and
four possible positions relative to the origin. The $G_8$ singleton
also contributes, giving
\[
 X=(1-p)^4+4p(1-p)^6,\qquad Y=p^8.
\]
To see that the lists of admissible animals are complete, note that
$d(A)=|A\cup\partial_z A|-1$ is nondecreasing under inclusion in a fixed
graph. In $G_4$ we have $d=9$ for a bent triple and $d=10$ for a
straight triple. In $G_8$ we have $d=11$ for an axial pair and $d=13$
for a diagonal pair. Every larger rooted animal contains a connected rooted subset
of the corresponding size, obtained by growing a tree from $0$.

\begin{table}[ht]
\caption{Bounds for $M=D=N$. At six decimal places we round
$S_{N,N},L_N$ down and $E_{N,N},U_N$ up.}
\label{tab:values}
\centering
\begin{tabular}{@{}r r r r r@{}}
\toprule
$N$ & $S_{N,N}$ & $E_{N,N}$ & $L_N$ & $U_N$\\
\midrule
12 & 0.594528 & 0.993844 & 0.070335 & 1.063677\\
16 & 0.592706 & 0.893105 & 0.126556 & 1.012981\\
24 & 0.593468 & 0.769519 & 0.195580 & 0.955496\\
32 & 0.593803 & 0.691789 & 0.237568 & 0.919726\\
42 & 0.594020 & 0.625411 & 0.272877 & 0.889369\\
\bottomrule
\end{tabular}
\end{table}

In Table~\ref{tab:values}, $L_N$ and $U_N$ are the endpoints in
\eqref{eq:direct}. The entries are rounded only after exact integration.
The bound $E_{N,N}$ applies to the unrounded sum. For the displayed
sum, adding $10^{-6}$ to the displayed error bound accounts for rounding.
At $N=16$ the first four decimal digits of the sum agree with Jacobsen's
estimate \cite{jacobsen}. The enclosure at that order does not certify
any of those digits. For comparison, Xu \cite[Theorem~1]{xu} reports
$0.592234395684<\pc<0.593227235021$.

The enumeration discards a connected set once $d(A)>D$. It counts each
translation class once and multiplies by $|A|$ to restore all possible
roots. A separate direct enumeration of rooted sets verifies the counts
through $D=17$ for $G_4$ and $D=20$ for $G_8$.

Mertens \cite{mertens} computes exact site-crossing probabilities for
finite squares. Mertens and Moore \cite{mm} use lattice animals for an asymptotic
expansion in the inverse dimension. In \eqref{eq:value} the coefficients
come from finite-cluster counts in dimension two. The series leaves open
whether $\pc$ has a closed form and whether it is rational.

\section*{AI disclosure}
GPT-6.3 Astra provided the proof presented in this paper.
The authors revised and formalized the proof.


\begin{thebibliography}{9}
\raggedright
\bibitem{dct}
H. Duminil-Copin and V. Tassion,
\emph{A new proof of the sharpness of the phase transition for Bernoulli
percolation and the Ising model}, Comm. Math. Phys. \textbf{343}
(2016), 725--745. \arx{1502.03050v3}.

\bibitem{gl}
G. R. Grimmett and Z. Li, \emph{Hyperbolic site percolation},
Random Structures Algorithms \textbf{66} (2025), no.~1, e21262.
\arx{2203.00981v3}.

\bibitem{jacobsen}
J. L. Jacobsen, \emph{Critical points of Potts and $O(N)$ models from
eigenvalue identities in periodic Temperley--Lieb algebras},
J. Phys. A \textbf{48} (2015), 454003. \arx{1507.03027}.

\bibitem{mertens}
S. Mertens, \emph{Exact site-percolation probability on the square lattice},
J. Phys. A \textbf{55} (2022), 334002.
\href{https://doi.org/10.1088/1751-8121/ac4195}{doi:10.1088/1751-8121/ac4195}.

\bibitem{mm}
S. Mertens and C. Moore,
\emph{Series expansion of the percolation threshold on hypercubic lattices},
J. Phys. A \textbf{51} (2018), 475001.
\href{https://doi.org/10.1088/1751-8121/aae65c}{doi:10.1088/1751-8121/aae65c}.
\arx{1805.02701}.

\bibitem{xu}
S. Xu, \emph{Two-sided bounds for site percolation on the square lattice},
\href{https://hexagonmath.org/2611.01212v4}{Hexagon 2611.01212v4}
(2026), preprint.
\end{thebibliography}
\end{document}